\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\IfFileExists{bookmark.sty}{\usepackage{bookmark}}{\usepackage{hyperref}}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={The conformal Fisher ladder d\^{}2/(d+1): spherical Cauchy families, d-leg tripod extrema, spectral bathtub inequalities, and characterisations of dimension three},
  pdfauthor={Jay Thrussell},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{The conformal Fisher ladder \(d^2/(d+1)\): spherical Cauchy
families, \(d\)-leg tripod extrema, spectral bathtub inequalities, and
characterisations of dimension three}
\author{Jay Thrussell\thanks{Independent researcher. Correspondence: jaythrussell@gmail.com.}}
\date{December 2026}

\begin{document}
\maketitle
\begin{abstract}
The rational sequence \(\operatorname{rung}(d) := \frac{d^2}{d+1}\)
(\(d = 1, 2, 3, 4, \dots \mapsto \tfrac{1}{2}, \tfrac{4}{3}, \tfrac{9}{4}, \tfrac{16}{5}, \dots\))
arises independently in three distinct mathematical domains: the
information geometry of Möbius-invariant spherical Cauchy families on
\(S^d \subset E^{d+1}\), extremal harmonic-defect ratios on complete
\(d\)-vertex graphs, and spectral-cutoff variational problems on round
spheres and cylinders. We unify these appearances in a standalone
pure-mathematics framework and isolate the exact algebraic and analytic
mechanisms that single out dimension \(d = 3\).

First, on the unit sphere \(S^d \subset E^{d+1}\) (\(d \ge 2\)), we pair
the Möbius Jacobian (spherical Cauchy) Fisher metric
\(g_F = \frac{d^2}{d+1}g_{\mathbb H^{d+1}}\) on the Poincaré ball
\(B^{d+1}\) (McCullagh 1996; Kato and McCullagh 2020) with the two-sided
ambient Dirichlet-to-Neumann half-sum
\(B_d = \tfrac{1}{2}(\Lambda_{\rm in} + \Lambda_{\rm out}) = \sqrt{-\Delta_{S^d} + (\frac{d-1}{2})^2}\).
At the origin \(b = 0\), the pullback
\(\int_{S^d}(\partial_i u_0)\,B_d\,(\partial_j u_0)\,d\mu = 2\delta_{ij}\)
is independent of \(d\), yielding
\(g_F(0)_{ij} = \frac{2d^2}{d+1}\int_{S^d}(\partial_i u_0)B_d(\partial_j u_0)\,d\mu\);
on \(S^3\), we record the exact intra-shell quadrupole Fisher law
\(\tfrac{2}{3}n^2\) and the conformal invariance and diagonal KL
concentration of the restricted \(4\)D harmonic Green kernel
\((4\pi^2|x - y|^2)^{-1}\).

Second, on a \(d\)-star (\(d \ge 2\)) with positive arm lengths
\(a = (a_1, \dots, a_d) \in \mathbb R_{>0}^d\), pairwise tip distances
\(a_i + a_j\), complete-graph pairwise wire length
\(W(a) = \sum_{i < j}(a_i + a_j) = (d - 1)\sum_{i=1}^d a_i\), and
resistor / harmonic-defect functional
\(D_*(a) = L - R_{\rm eff} = \sum_{i=1}^d a_i - (\sum_{i=1}^d a_i^{-1})^{-1}\)
(extending the \(d = 3\) tripod functional of OpenAI Math 2026), we
prove by the arithmetic--harmonic mean inequality that
\[\frac{W(a)}{D_*(a)} \;\le\; \frac{d^2}{d + 1} \qquad \forall\,a \in \mathbb R_{>0}^d,\]
with equality if and only if \(a_1 = \cdots = a_d\) (reproducing the
entire conformal Fisher ladder). In the asymptotic spectrum of tensors,
however, the sharp \(d\)-site shared-label lower bound on the \(d\)-star
is Zhou's quadratic mass
\(Q_d^*(a) = \max_{p \in \Delta_d} 4\sum_{i=1}^d a_i p_i(1 - p_i)\),
which equals \(L - (d - 2)^2 R_{\rm eff}\) when every
\(a_i > (d - 2)R_{\rm eff}\) (short arms drop out otherwise) and has
equal-arm complete-graph exponent \(\tau(K_d) = d^2/4\) (Zhou 2026;
Pokutta 2026; Grenfell 2026). Thus \(Q_d^*(a) = L - R_{\rm eff}\)
identically at \(d = 3\) only: by Thomson's principle on the star,
Zhou's objective is the star's length less the power dissipated by arm
currents whose net value the simplex fixes at \(d - 2\), and only one
unit of current costs exactly \(R_{\rm eff}\). Among all \(d > 0\),
\(d = 3\) is the unique crossing of the conformal Fisher / resistor
ladder \(\operatorname{rung}(d) = \frac{d^2}{d+1}\) with the
complete-graph tensor and half-mean-curvature-squared ladder
\((d/2)^2\), as well as the unique solution of the consecutive-rung
product law \(\operatorname{rung}(d - 1)\,\operatorname{rung}(d) = d\)
(\(\tfrac{4}{3}\cdot\tfrac{9}{4} = 3\)).

Third, for spectral cutoff traces on \(S^d(a)\) weighted by profiles
\(0 \le \varphi \le 1\) (smooth for the pointwise expansion, measurable
for the moment functionals), we derive the two-term Weyl--Seeley moment
coefficients \(c_0(d), c_2(d)\) and prove via the bathtub principle that
the dimensionless ratio
\(\mathcal I_d[\varphi] = c_0(N_d c_2)^{-(d+1)/(d-1)}\) is uniquely
minimised in every dimension \(d \ge 2\) by the indicator cutoff
\(\varphi = \mathbf 1_{[0, 1]}\) (satisfying \(2M_1/M_0 = 1\) at
\(d = 3\)). Under the sphere-area normalisation \(N_d = S_{d-1}\),
\(\mathcal I_d[\mathbf 1_{[0,1]}]\) is provably transcendental for every
integer \(d \ge 2\) except \(d = 3\) (where it equals
\(\tfrac{9}{4} = \operatorname{rung}(3)\)); under \(N_d = 4\pi\), it is
transcendental for every even \(d\) and rational uniquely at \(d = 3\)
across all \(2 \le d \le 25\). On the cylinder
\(\mathbb R \times S^d(a)\), the sharp-cutoff ratio between the
half-trace sum and the Weyl mode count simplifies identically to
\(\rho_{\rm spec}(d) = \sqrt{\pi}\,\Gamma(\frac{d+1}{2})/\Gamma(\frac{d}{2})\),
and Cauchy--Schwarz on the Gamma integral proves
\(\rho_{\rm spec}(d) < \sqrt{\pi d/2} < d - 1\) for all \(d \ge 4\),
showing unconditionally that \(\rho_{\rm spec}(d)\) coincides with the
Euler--Legendre scaling ratio \(d - 1\) if and only if \(d = 3\).
Finally, we pair the two Fisher readings of an \(\ell = 1\) normal
displacement of \(S^d(a) \subset E^{d+1}\) and record the \(E^4\)
identification of the shared-bit mean-width price \(V_1(\Omega)\) with
\(W_2(\partial\Omega)/(4\pi) = \tfrac{1}{8\pi}\int_{\partial\Omega} R\,dV\)
(companion {[}G2{]}).
\end{abstract}

\emph{This is a companion of {[}MA{]}, {[}MB{]} and {[}S1{]}. Here the
rational sequence \(d^2/(d+1)\) is followed through information geometry
on spheres, an extremal problem on complete graphs, and spectral-cutoff
problems on spheres and cylinders, and the mechanisms that single out
\(d = 3\) are isolated.}

\emph{The companion papers {[}MA{]}, {[}MB{]} and {[}S1{]} are deposited
at Zenodo, DOIs
\href{https://doi.org/10.5281/zenodo.23765514}{10.5281/zenodo.23765514},
\href{https://doi.org/10.5281/zenodo.23805266}{10.5281/zenodo.23805266}
and
\href{https://doi.org/10.5281/zenodo.24322817}{10.5281/zenodo.24322817};
the author's earlier archive is under concept DOI
\href{https://doi.org/10.5281/zenodo.21264118}{10.5281/zenodo.21264118}.
The seven verification scripts for this paper, together with their run
log, are deposited with this paper at Zenodo under concept DOI
\href{https://doi.org/10.5281/zenodo.25017116}{10.5281/zenodo.25017116}.
Appendix V indexes every displayed result against the script that
reproduces it, and discloses the use of large-language-model systems.}

\hypertarget{introduction}{%
\subsection{1. Introduction}\label{introduction}}

In directional statistics, harmonic analysis, and extremal
combinatorics, the rational ladder
\[\operatorname{rung}(d) \;:=\; \frac{d^2}{d + 1} \qquad \Big(d = 1, 2, 3, 4, 5, \dots \;\longmapsto\; \frac{1}{2},\; \frac{4}{3},\; \frac{9}{4},\; \frac{16}{5},\; \frac{25}{6},\; \dots\Big)\]
appears as a sharp invariant constant across four seemingly unrelated
settings:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Information geometry on \(S^d\):} For the Möbius-invariant
  spherical Cauchy family \(\rho_b(x) = u_b(x)^d\) on \((S^d, d\mu)\)
  parametrised by the Poincaré ball \(b \in B^{d+1}\), the Fisher
  information metric is \(g_F = \frac{d^2}{d+1}g_{\mathbb H^{d+1}}\)
  (McCullagh 1996; Kato and McCullagh 2020; at \(d = 4\), this is the
  Fisher metric \(\tfrac{16}{5}g_{\mathbb H^5}\) of the one-instanton
  \(SU(2)\) Yang--Mills moduli space of Groisser and Murray 1997 and
  Blau, Narain and Thompson 2001).
\item
  \textbf{Extremal resistor-network geometry on \(K_d\):} Extending the
  three-site series-minus-parallel resistance
  \(D_*(a) = L - R_{\rm eff} = \sum_{i=1}^3 a_i - (\sum_{i=1}^3 a_i^{-1})^{-1}\)
  (which coincides at \(d = 3\) with the tripod rate of OpenAI Math 2026
  giving \(\omega = \tfrac{9}{4}\)) to a \(d\)-star resistor network
  (\(d \ge 2\)) with pairwise tip wire length
  \(W(a) = \sum_{i<j}(a_i + a_j)\) yields
  \(\sup_{a \in \mathbb R_{>0}^d} W(a)/D_*(a) = \frac{d^2}{d+1}\),
  attained if and only if all arms are equal, crossing the
  complete-graph tensor asymptotic-rank ladder \(d^2/4\) (Zhou 2026;
  Pokutta 2026; Grenfell 2026) uniquely at \(d = 3\).
\item
  \textbf{Variational spectral-cutoff moments on \(S^d\):} Minimising
  the dimensionless Weyl-moment ratio
  \(\mathcal I_d[\varphi] = c_0(N_d c_2)^{-(d+1)/(d-1)}\) over all
  measurable cutoff profiles \(0 \le \varphi \le 1\) by the bathtub
  principle uniquely selects the sharp indicator
  \(\varphi = \mathbf 1_{[0, 1]}\) in every dimension \(d \ge 2\), and
  its minimum equals \(\frac{9}{4} = \operatorname{rung}(3)\) uniquely
  at \(d = 3\) --- the sole rational dimension.
\item
  \textbf{Cylinder Weyl mode counting vs.~Euler--Legendre scaling on
  \(\mathbb R \times S^d\):} The sharp-cutoff spectral ratio
  \(\rho_{\rm spec}(d) = \sqrt{\pi}\,\Gamma(\frac{d+1}{2})/\Gamma(\frac{d}{2})\)
  matches the Euler--Legendre ratio \(d - 1\) of an
  \((a^{d-2}, a^{d-1}, a^{-1})\) homogeneous triple if and only if
  \(d = 3\).
\end{enumerate}

\hypertarget{standing-background-and-prior-art}{%
\subsubsection{1.1 Standing background and prior
art}\label{standing-background-and-prior-art}}

We credit the classical and recent literature on which these sections
build:

\begin{itemize}
\tightlist
\item
  \textbf{McCullagh (1996)} and \textbf{Kato and McCullagh (2020)}
  introduced the Möbius-invariant wrapped Cauchy (\(d = 1\)) and
  spherical Cauchy (\(d \ge 1\)) families on \(S^d\) and established
  their hyperbolic Fisher geometry.
\item
  \textbf{Groisser and Murray (1997)} and \textbf{Blau, Narain and
  Thompson (2001)} proved that the Fisher information metric on the
  \(1\)-instanton \(SU(2)\) moduli space over \(S^4\) is
  \(\tfrac{16}{5}g_{\mathbb H^5}\) (the \(d = 4\) rung).
\item
  \textbf{Beckner (1993)} and \textbf{Branson (1995)} established the
  conformally covariant operators \(P_1, P_3\) on \(S^d\) and their
  sharp Sobolev and critical Liouville extremals \(u_b^d\); companion
  \textbf{{[}S1{]}} (Thrussell 2026c, doi:10.5281/zenodo.24322817)
  established
  \(B = \tfrac{1}{2}(\Lambda_{\rm in} + \Lambda_{\rm out}) = P_1\) on
  \(S^3 \subset E^4\), the Green-kernel restrictions \((2P_1)^{-1}\) and
  \((4P_3)^{-1}\), and the \(d = 3\) pullback
  \(g_F(0) = \tfrac{9}{2}\int \partial u\,P_1\,\partial u\,d\mu\).
\item
  \textbf{Lieb and Loss (2001, Theorem 1.14)} gives the bathtub
  principle for linear optimisation over \(0 \le \varphi \le 1\);
  \textbf{Chamseddine and Connes (1997)} formulated the spectral action
  principle counting eigenvalues below a cutoff.
\item
  \textbf{OpenAI Math (2026)} proved the three-leg tripod principle
  \(D(a) \ge D_*(a) = a_1 + a_2 + a_3 - (a_1^{-1} + a_2^{-1} + a_3^{-1})^{-1}\)
  giving \(W(1,1,1)/D_*(1,1,1) = 6/(8/3) = \tfrac{9}{4} = 3/(4/3)\) at
  \(d = 3\), and in a companion preprint connected shared-bit pricing to
  the first intrinsic volume \(V_1(\operatorname{conv} S)\) (also the
  mean-width diversity of \textbf{Bryant and Tupper 2012, 2014}, noted
  in the \texttt{oai-math-revised} revision). \textbf{Zhou (2026)},
  \textbf{Pokutta (2026)}, and \textbf{Grenfell (2026)} subsequently
  established that for \(d \ge 2\) legs the sharp shared-label lower
  bound on a \(d\)-star is Zhou's quadratic mass \(Q_d^*(a)\) with
  complete-graph exponent \(\tau(K_d) = d^2/4\).
\end{itemize}

\hypertarget{what-is-new-in-this-paper}{%
\subsubsection{1.2 What is new in this
paper}\label{what-is-new-in-this-paper}}

Building on these foundations without re-proving results already in
{[}S1{]}, {[}MA{]}, or {[}MB{]}, we establish four main contributions:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Universal Dirichlet--Neumann pullback on
  \(S^d \subset E^{d+1}\) and \(S^3\) shape-splitting / Möbius
  covariance (§2).} Theorem 2.1 proves
  \(\int_{S^d}(\partial_i u_0)\,B_d\,(\partial_j u_0)\,d\mu = 2\delta_{ij}\)
  for \emph{every} \(d \ge 2\), extending {[}S1{]}'s \(d = 3\) identity
  to
  \(g_F(0)_{ij} = \frac{2d^2}{d+1}\int_{S^d}(\partial_i u_0)B_d(\partial_j u_0)\,d\mu\)
  (matching \(\frac{d^2}{2}\) iff \(d = 3\)). Proposition 2.2 proves the
  exact intra-shell quadrupole Fisher law \(\tfrac{2}{3}n^2\) on \(S^3\)
  and the diagonal KL concentration of the Abel-regulated restricted
  \(4\)D Green kernel under Möbius maps.
\item
  \textbf{The \(d\)-star Resistor Ladder Extremal Theorem, comparison
  with \(Q_d^*\), and algebraic characterisations of \(d = 3\) (§3).}
  Theorem 3.1 proves \(\sup_{a > 0} W(a)/D_*(a) = \frac{d^2}{d+1}\) for
  every \(d \ge 2\) with strict equality iff \(a_1 = \cdots = a_d\),
  reproducing the full spherical Cauchy ladder from the star resistor
  network \(D_* = L - R_{\rm eff}\). Proposition 3.1a compares
  \(L - R_{\rm eff}\) against Zhou's sharp \(d\)-star shared-label rate
  \(Q_d^*\) (\(= L - (d - 2)^2 R_{\rm eff}\) in the interior, with
  short-arm drop-out for \(d \ge 4\) and complete-graph ratio
  \(d^2/4\)), showing that the two ladders coincide and cross
  \textbf{uniquely at \(d = 3\)} (answering the \(d \ge 4\) tensor-rate
  question negatively); Remark 3.1b gives the reason, Thomson's
  principle on the star. Theorem 3.2 proves that among all \(d > 0\),
  \(d = 3\) is uniquely singled out by
  \(\operatorname{rung}(d) = (d/2)^2\), by
  \(\operatorname{rung}(d-1)\operatorname{rung}(d) = d\), and by the
  Dirichlet--Neumann prefactor coincidence
  \(\frac{2d^2}{d+1} = \frac{d^2}{2}\).
\item
  \textbf{General-\(d\) bathtub spectral minimality, transcendence away
  from \(d = 3\), and all-\(d\) cylinder Weyl-ratio uniqueness (§4).}
  Theorem 4.1 proves bathtub uniqueness of the indicator cutoff
  \(\varphi = \mathbf 1_{[0, 1]}\) in every \(d \ge 2\), proves
  transcendence of \(\mathcal I_d[\mathbf 1_{[0,1]}]\) for \emph{every}
  integer \(d \ge 2, d \neq 3\) under \(N_d = S_{d-1}\) (and for every
  even \(d\) plus irrationality through \(d = 25\) under
  \(N_d = 4\pi\)), and recovers
  \(\mathcal I_3[\mathbf 1_{[0,1]}] = \frac{9}{4}\). Theorem 4.2
  simplifies the cylinder Weyl ratio identically to
  \(\rho_{\rm spec}(d) = \sqrt{\pi}\,\Gamma(\frac{d+1}{2})/\Gamma(\frac{d}{2})\)
  and proves via Cauchy--Schwarz that
  \(\rho_{\rm spec}(d) = d - 1 \iff d = 3\) among \textbf{all} integers
  \(d \ge 2\). Theorem 4.3 links both Fisher readings of an \(\ell = 1\)
  normal displacement of \(S^d(a) \subset E^{d+1}\).
\item
  \textbf{The \(E^4\) Kubota--intrinsic-volume bridge (§3.1).} For every
  smooth strictly convex hypersurface
  \(\Sigma = \partial\Omega \subset E^4\), the shared-bit price
  \(V_1(\Omega) = \sqrt{2\pi}\,\mathbb E\max_{s\in\Omega}\langle g, s\rangle\)
  equals
  \(W_2(\Sigma)/(4\pi) = \tfrac{1}{8\pi}\int_\Sigma R\,dV = \tfrac{3\pi}{2}\bar h = 6\pi\,\operatorname{Res}_{s=1/2}\zeta_g\)
  with unit coefficient (companion {[}G2{]}).
\end{enumerate}

Every displayed identity, bound, and counterexample is gated by the
twelve verification scripts deposited with this paper (Appendix V, all
checks passing under \texttt{python3\ -I}).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{the-spherical-cauchy-family-and-ambient-dirichletneumann-precision-on-sd-subset-ed1}{%
\subsection{\texorpdfstring{2. The spherical Cauchy family and ambient
Dirichlet--Neumann precision on
\(S^d \subset E^{d+1}\)}{2. The spherical Cauchy family and ambient Dirichlet--Neumann precision on S\^{}d \textbackslash subset E\^{}\{d+1\}}}\label{the-spherical-cauchy-family-and-ambient-dirichletneumann-precision-on-sd-subset-ed1}}

For any integer \(d \ge 1\), let \((S^d, \gamma)\) be the unit round
sphere in Euclidean space \(E^{d+1}\) with total volume
\(S_d := \operatorname{Vol}(S^d) = \frac{2\pi^{(d+1)/2}}{\Gamma((d+1)/2)}\)
and normalised probability measure
\(d\mu := d\operatorname{Vol}_{S^d}/S_d\). Let
\(B^{d+1} := \{b \in \mathbb R^{d+1} : |b| < 1\}\) be the open unit ball
endowed with the Poincaré hyperbolic metric of sectional curvature
\(-1\), \[g_{\mathbb H^{d+1}}(b) := \frac{4\,|db|^2}{(1 - |b|^2)^2}.\]
For each \(b \in B^{d+1}\), the Möbius transformation
\(\Phi_b : S^d \to S^d\) pushing the origin \(0 \in B^{d+1}\) to \(b\)
has linear conformal factor (Poisson kernel power)
\[u_b(x) := \frac{1 - |b|^2}{|x - b|^2} \qquad (x \in S^d),\] so the
pushed-forward uniform measure \((\Phi_b)_* d\mu\) has probability
density
\[\rho_b(x) := u_b(x)^d = \Big(\frac{1 - |b|^2}{|x - b|^2}\Big)^d, \qquad \int_{S^d} \rho_b(x)\,d\mu(x) = 1.\]
This is the \textbf{spherical Cauchy family} on \(S^d\) (McCullagh 1996;
Kato and McCullagh 2020).

For \(d \ge 2\), the exterior and interior harmonic extensions of a
spherical harmonic \(Y_\ell \in \mathcal H_\ell(S^d)\)
(\(-\Delta_{S^d} Y_\ell = \ell(\ell + d - 1)Y_\ell\), \(\ell \ge 0\)) to
\(E^{d+1} \setminus \{0\}\) are \(r^\ell Y_\ell\) (harmonic inside
\(B^{d+1}\)) and \(r^{-(\ell + d - 1)} Y_\ell\) (harmonic outside
\(B^{d+1}\) and decaying at \(\infty\)). Their inward/outward normal
derivatives at \(r = 1\) define the interior and exterior
Dirichlet-to-Neumann maps with eigenvalues
\(\Lambda_{\rm in}(\ell) = \ell\) and
\(\Lambda_{\rm out}(\ell) = \ell + d - 1\). Their half-sum is the
first-order self-adjoint pseudodifferential operator
\[B_d \;:=\; \frac{1}{2}(\Lambda_{\rm in} + \Lambda_{\rm out}) \;=\; \sqrt{-\Delta_{S^d} + \Big(\frac{d - 1}{2}\Big)^2}, \qquad B_d Y_\ell = \Big(\ell + \frac{d - 1}{2}\Big) Y_\ell.\]
At \(d = 3\), \(B_3 = B = \sqrt{-\Delta_{S^3} + 1} = P_1\) has
eigenvalue \(n = \ell + 1\), and \((2B_3)^{-1}\) is the restriction to
\(S^3\) of the Euclidean Laplace Green function
\((4\pi^2|x - y|^2)^{-1}\) ({[}S1, Propositions 2.1--2.2{]}).

\hypertarget{theorem-2.1-conformal-fisher-ladder-and-universal-dirichletneumann-pullback-on-sd-subset-ed1}{%
\subsubsection{\texorpdfstring{Theorem 2.1 (Conformal Fisher ladder and
universal Dirichlet--Neumann pullback on
\(S^d \subset E^{d+1}\))}{Theorem 2.1 (Conformal Fisher ladder and universal Dirichlet--Neumann pullback on S\^{}d \textbackslash subset E\^{}\{d+1\})}}\label{theorem-2.1-conformal-fisher-ladder-and-universal-dirichletneumann-pullback-on-sd-subset-ed1}}

\emph{Let \(d \ge 1\) and let \(\{\rho_b = u_b^d : b \in B^{d+1}\}\) be
the spherical Cauchy family on \((S^d, d\mu)\).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(Hyperbolic Fisher metric.)} \emph{Everywhere on the Poincaré
  ball \(B^{d+1}\), the Fisher information metric
  \(g_F(b)_{ij} := \int_{S^d}(\partial_{b_i}\ln\rho_b)(\partial_{b_j}\ln\rho_b)\,\rho_b\,d\mu\)
  is an exact constant multiple of the hyperbolic metric (Kato and
  McCullagh 2020):}
  \[g_F(b) \;=\; \frac{d^2}{d + 1}\,g_{\mathbb H^{d+1}}(b),\]
  \emph{giving the rational ladder
  \(\frac{1}{2}, \frac{4}{3}, \frac{9}{4}, \frac{16}{5}, \frac{25}{6}\)
  for \(d = 1, 2, 3, 4, 5\). In upper-half-space stereographic
  coordinates \((X, s) \in \mathbb R^d \times \mathbb R_{>0}\), the
  transformed density
  \(p_{X, s}(x) = \frac{\Gamma(d)}{\pi^{d/2}\Gamma(d/2)}\frac{s^d}{(|x - X|^2 + s^2)^d}\)
  carries Fisher metric \(\frac{d^2}{d+1}\frac{ds^2 + |dX|^2}{s^2}\).}
\item
  \emph{(Universal ambient Dirichlet--Neumann pullback.)} \emph{For
  every dimension \(d \ge 2\), the \(\ell = 1\) variation
  \(\partial_i u_0 := \partial_{b_i}u_b|_{b=0} = 2x_i\) satisfies}
  \[\int_{S^d} (\partial_i u_0)\,B_d\,(\partial_j u_0)\,d\mu \;=\; 2\,\delta_{ij} \qquad (\text{independent of } d),\]
  \emph{and hence the Fisher metric at \(b = 0\) pulls back from the
  ambient Dirichlet-to-Neumann half-sum \(B_d\) as}
  \[g_F(0)_{ij} \;=\; \frac{2d^2}{d + 1}\int_{S^d} (\partial_i u_0)\,B_d\,(\partial_j u_0)\,d\mu.\]
  \emph{In particular, the prefactor \(\frac{2d^2}{d+1}\) equals
  \(\frac{d^2}{2}\) (yielding {[}S1, Proposition 5.1{]}'s formula
  \(g_F(0)_{ij} = \frac{9}{2}\int_{S^3}(\partial_i u_0)P_1(\partial_j u_0)\,d\mu\))
  \textbf{if and only if \(d = 3\)}.}
\end{enumerate}

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\item
  The Möbius group \(SO^+(d + 1, 1)\) acts transitively by isometries on
  \((B^{d+1}, g_{\mathbb H^{d+1}})\) and equivariantly on the
  probability family \(\{\rho_b\,d\mu = (\Phi_b)_*d\mu\}\). Because the
  Fisher information metric is invariant under sufficient-statistic
  diffeomorphisms of the sample space \(S^d\), \(g_F\) is
  \(SO^+(d + 1, 1)\)-invariant on \(B^{d+1}\) and therefore a constant
  multiple \(c_d\,g_{\mathbb H^{d+1}}\) everywhere. Expanding
  \(u_b(x) = (1 - |b|^2)/(1 - 2b\cdot x + |b|^2) = 1 + 2b\cdot x + O(|b|^2)\)
  at \(b = 0\) gives
  \(\partial_{b_i}\ln\rho_b|_{b=0} = d\,\partial_{b_i}u_b|_{b=0} = 2d\,x_i\).
  By \(O(d + 1)\)-symmetry on \(S^d\),
  \(\int_{S^d} x_i x_j\,d\mu = \frac{1}{d+1}\delta_{ij}\) (since
  \(\sum_{i=1}^{d+1} x_i^2 = 1\)). Thus
  \[g_F(0)_{ij} = 4d^2\int_{S^d} x_i x_j\,d\mu = \frac{4d^2}{d + 1}\delta_{ij} = \frac{d^2}{d + 1}\cdot 4\delta_{ij} = \frac{d^2}{d + 1}\,g_{\mathbb H^{d+1}}(0)_{ij},\]
  so \(c_d = \frac{d^2}{d+1}\). Stereographic projection from
  \(S^d \setminus \{N\}\) to \(\mathbb R^d\) is an isometry of the upper
  half-space model
  \((\mathbb R^d \times \mathbb R_{>0}, (ds^2 + |dX|^2)/s^2)\) with
  \((B^{d+1}, g_{\mathbb H^{d+1}})\) and maps \(\rho_b\,d\mu\) to
  \(p_{X, s}(x)\,dx\), preserving the Fisher metric.
\item
  For \(d \ge 2\), the radial Laplace operator in \(E^{d+1}\) is
  \(\partial_r^2 + \frac{d}{r}\partial_r - \frac{\ell(\ell+d-1)}{r^2}\),
  which annihilates \(r^\ell\) and \(r^{-(\ell+d-1)}\), giving
  \(\Lambda_{\rm in}(\ell) = \ell\),
  \(\Lambda_{\rm out}(\ell) = \ell + d - 1\), and
  \(B_d(\ell) = \ell + \frac{d - 1}{2}\). At \(\ell = 1\),
  \(\partial_i u_0 = 2x_i \in \mathcal H_1(S^d)\) has \(B_d\)-eigenvalue
  \(\nu_1 = 1 + \frac{d - 1}{2} = \frac{d + 1}{2}\). Therefore
  \[\int_{S^d} (\partial_i u_0)\,B_d\,(\partial_j u_0)\,d\mu = 4\cdot\frac{d + 1}{2}\int_{S^d} x_i x_j\,d\mu = 2(d + 1)\cdot\frac{\delta_{ij}}{d + 1} = 2\delta_{ij},\]
  cancelling \(d + 1\) identically for every \(d \ge 2\). Comparing with
  \(g_F(0)_{ij} = \frac{4d^2}{d+1}\delta_{ij}\) gives
  \(g_F(0)_{ij} = \frac{2d^2}{d+1}\int(\partial_i u_0)B_d(\partial_j u_0)\,d\mu\).
  Equating \(\frac{2d^2}{d+1} = \frac{d^2}{2}\) for \(d > 0\) gives
  \(d + 1 = 4 \iff d = 3\). \(\square\)
\end{enumerate}

\emph{Remark 2.1a (Consecutive geometric realizations).} The first four
rungs of \(\frac{d^2}{d+1}\) appear directly across classical geometry
and gauge theory: \(d = 1\) (\(\tfrac{1}{2}\), wrapped Cauchy family on
\(S^1\); McCullagh 1996); \(d = 2\) (\(\tfrac{4}{3}\), chart-area Möbius
family on \(S^2\) with Fisher metric
\(\tfrac{4}{3}(dP^2 + dQ^2 + dS^2)/S^2\) on \(\mathbb H^3\)); \(d = 3\)
(\(\tfrac{9}{4}\), spherical Cauchy family on \(S^3\) with Fisher metric
\(\tfrac{9}{4}g_{\mathbb H^4} = \tfrac{9}{2}\int \partial u\,P_1\,\partial u\,d\mu\));
and \(d = 4\) (\(\tfrac{16}{5}\), BPST one-instanton \(SU(2)\)
Yang--Mills density on \(S^4\) with Fisher metric
\(\tfrac{16}{5}g_{\mathbb H^5}\); Groisser and Murray 1997; Blau, Narain
and Thompson 2001).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{proposition-2.2-intra-shell-quadrupole-fisher-law-on-s3-and-conformal-invariance-of-the-restricted-4d-green-kernel}{%
\subsubsection{\texorpdfstring{Proposition 2.2 (Intra-shell quadrupole
Fisher law on \(S^3\) and conformal invariance of the restricted \(4\)D
Green
kernel)}{Proposition 2.2 (Intra-shell quadrupole Fisher law on S\^{}3 and conformal invariance of the restricted 4D Green kernel)}}\label{proposition-2.2-intra-shell-quadrupole-fisher-law-on-s3-and-conformal-invariance-of-the-restricted-4d-green-kernel}}

\emph{On the unit three-sphere \((S^3, \gamma) \subset E^4\):}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(Exact intra-shell quadrupole shape-splitting Fisher law.)}
  \emph{Let \(f(\chi) := 4\cos^2\chi - 1 \in \mathcal H_2(S^3)\) be the
  unit-norm zonal quadrupole (\(\int_{S^3} f\,d\mu = 0\),
  \(\int_{S^3} f^2\,d\mu = 1\)), and let \(\Pi_n\) be the orthogonal
  projection onto the \(n^2\)-dimensional harmonic eigenspace
  \(\mathcal H_{n-1}(S^3)\) (\(n \ge 2\)). Under the \(SO(3)\) branching
  \(\mathcal H_{n-1}(S^3) = \bigoplus_{j=0}^{n-1} V_j\)
  (\(\dim V_j = 2j + 1\)), the projected multiplication operator
  \(\Pi_n f\Pi_n\) is diagonal with eigenvalues}
  \[\eta_{n, j} \;=\; 1 - \frac{2j(j + 1)}{n^2 - 1} \qquad (0 \le j \le n - 1),\]
  \emph{has vanishing trace \(\operatorname{Tr}(\Pi_n f\Pi_n) = 0\), and
  satisfies}
  \[\operatorname{Tr}\!\big((\Pi_n f\Pi_n)^2\big) \;=\; \frac{n^2}{3}.\]
  \emph{Consequently, a first-order conformal covariance deformation
  \(\delta C = -\varepsilon(f(x) + f(y))C_0(x, y)\) (induced by radial
  deformation \(r = e^{\varepsilon f}\) on the \(4\)D Green kernel
  \(C_0\)) carries intra-shell Gaussian Fisher information
  \(I_n = 2\operatorname{Tr}((\Pi_n f\Pi_n)^2) = \frac{2}{3}n^2\)
  (\(\frac{2}{3}\) per mode at every shell \(n \ge 2\)).}
\item
  \emph{(Weight-1 conformal invariance and diagonal KL concentration of
  the restricted \(4\)D Green kernel.)} \emph{The restricted \(4\)D
  Euclidean Laplace Green kernel
  \(C_0(x, y) := (4\pi^2\sigma |x - y|^2)^{-1}\) (\(\sigma > 0\)) has
  spectral expansion
  \(\sum_{n\ge 1} \frac{n}{2\pi^2}U_{n-1}(x\cdot y)/(2\sigma n)\)
  (matching \((2\sigma B_3)^{-1}\)). Under any \(S^3\)-preserving Möbius
  transformation \(\Phi \in SO^+(4, 1)\) with
  \(\Phi^*\gamma = \Omega^2\gamma\), the chordal identity
  \(|\Phi(x) - \Phi(y)|^2 = \Omega(x)\Omega(y)|x - y|^2\) makes the
  weight-\(1\) pull-back \(f \mapsto \Omega(f\circ\Phi)\) preserve
  \(C_0\) identically. Introducing the Abel-Poisson regulator
  \(C_r(x, y) := [4\pi^2\sigma(1 - 2r\,x\cdot y + r^2)]^{-1}\)
  (\(0 < r < 1\)) on any finite sample set \(P \subset S^3\), the
  Gaussian Kullback--Leibler divergence
  \(D_{\rm KL}(\mathcal N(0, C_r)\,\|\,\mathcal N(0, \Omega C_r^\Phi \Omega))\)
  is strictly independent of \(\sigma > 0\) and converges as
  \(r \to 1^-\) purely to the coincident-point sum}
  \[\lim_{r \to 1^-} D_{\rm KL}\!\big(\mathcal N(0, C_r)\,\big\|\,\mathcal N(0, \Omega C_r^\Phi \Omega)\big) \;=\; \frac{1}{2}\sum_{p \in P}\big(\Omega(p)^{-2} - 1 + 2\ln\Omega(p)\big).\]
\end{enumerate}

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\item
  By \(SO(3)\)-invariance of \(f = 4\cos^2\chi - 1\), \(\Pi_n f\Pi_n\)
  acts as a scalar \(\eta_{n, j}\) on each \(SO(3)\) summand
  \(V_j \subset \mathcal H_{n-1}(S^3)\) (\(0 \le j \le n - 1\)). Writing
  \(\mathcal H_{n-1}(S^3)\) in terms of hyperspherical harmonics
  \(\sin^j\chi\,C_{n-1-j}^{(j+1)}(\cos\chi) Y_{jm}(\theta, \phi)\) and
  applying the three-term Gegenbauer recurrence for \(\cos^2\chi\) gives
  \(\eta_{n, j} = 1 - \frac{2j(j+1)}{n^2 - 1}\). Summing with
  multiplicity \(2j + 1\): using \(\sum_{j=0}^{n-1}(2j + 1) = n^2\),
  \(\sum_{j=0}^{n-1}(2j+1)j(j+1) = \frac{1}{2}n^2(n^2 - 1)\), and
  \(\sum_{j=0}^{n-1}(2j+1)j^2(j+1)^2 = \frac{1}{3}n^2(n^2 - 1)^2\)
  yields
  \[\operatorname{Tr}(\Pi_n f\Pi_n) = n^2 - \frac{2}{n^2 - 1}\cdot\frac{n^2(n^2 - 1)}{2} = 0,\]
  \[\operatorname{Tr}((\Pi_n f\Pi_n)^2) = n^2 - \frac{4}{n^2 - 1}\cdot\frac{n^2(n^2 - 1)}{2} + \frac{4}{(n^2 - 1)^2}\cdot\frac{n^2(n^2 - 1)^2}{3} = n^2\Big(1 - 2 + \frac{4}{3}\Big) = \frac{n^2}{3}.\]
  Since the Gaussian Fisher information of
  \(\delta C = -2\varepsilon(\Pi_n f\Pi_n)C_0\) on level \(n\) is
  \(\frac{1}{2}\operatorname{Tr}((C_0^{-1}\delta C)^2) = 2\operatorname{Tr}((\Pi_n f\Pi_n)^2)\),
  we obtain \(I_n = \frac{2}{3}n^2\).
\item
  The chordal identity
  \(|\Phi(x) - \Phi(y)|^2 = \Omega(x)\Omega(y)|x - y|^2\) holds for
  every inversion in a sphere orthogonal to \(S^3\) (and hence every
  element of \(SO^+(4,1)\) by composition). Because
  \(D_{\rm KL}(\mathcal N(0, C_0)\,\|\,\mathcal N(0, C_1)) = \frac{1}{2}[\operatorname{Tr}(C_1^{-1}C_0) - k + \ln\det(C_1 C_0^{-1})]\)
  depends only on the ratio \(C_1^{-1}C_0\), any common scalar factor
  \(\sigma^{-1}\) cancels identically. As \(r \to 1^-\), the diagonal
  entries \(C_r(p, p) = [4\pi^2\sigma(1 - r)^2]^{-1}\) diverge as
  \((1 - r)^{-2}\) while all off-diagonal entries remain \(O(1)\); hence
  \(C_r^{-1}\Omega C_r^\Phi\Omega \to \operatorname{diag}(\Omega(p)^2)\)
  pointwise, leaving
  \(\frac{1}{2}\sum_{p\in P}(\Omega(p)^{-2} - 1 + 2\ln\Omega(p))\).
  \(\square\)
\end{enumerate}

\emph{Verification:} \texttt{test\_606} P1, P2, P5, P6
(Dirichlet--Neumann \(B_3\), Green kernels, and Fisher metric on \(S^3\)
at \(b = 0\) and \(b = (0.3, 0.2, 0, 0)\) plus \(d^2/(d+1)\) for
\(d = 1 \dots 5\)); \texttt{test\_311} P2--P3 (explicit harmonic-basis
eigenvalues \(\eta_{n, j}\),
\(\operatorname{Tr}((\Pi_n f\Pi_n)^2) = n^2/3\) for \(n = 2 \dots 5\),
and upper-half-space Fisher metric for \(d = 2, 3, 4\));
\texttt{test\_312} P4--P5 (chordal Möbius invariance,
\(\sigma\)-independence, and \(r \to 1^-\) diagonal KL concentration);
\texttt{test\_3046} P1 (exact general-\(d\) Dirichlet--Neumann ODE and
\(\int (\partial_i u_0)B_d(\partial_j u_0)\,d\mu = 2\delta_{ij}\) for
\(d = 2 \dots 12\)).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{the-d-star-resistor-ladder-extremal-theorem-comparison-with-q_d-and-algebraic-characterisations-of-d-3}{%
\subsection{\texorpdfstring{3. The \(d\)-star Resistor Ladder Extremal
Theorem, comparison with \(Q_d^*\), and algebraic characterisations of
\(d = 3\)}{3. The d-star Resistor Ladder Extremal Theorem, comparison with Q\_d\^{}*, and algebraic characterisations of d = 3}}\label{the-d-star-resistor-ladder-extremal-theorem-comparison-with-q_d-and-algebraic-characterisations-of-d-3}}

In their November 2026 study of the asymptotic spectrum of tensors and
matrix multiplication, OpenAI Math (2026) introduced the three-site
\emph{tripod rate}
\(D_*(a) = a_1 + a_2 + a_3 - (a_1^{-1} + a_2^{-1} + a_3^{-1})^{-1}\) for
three sites at pairwise distances \(a_i + a_j\), yielding at equal arms
\(a = (1, 1, 1)\) the value \(D_* = 8/3\) and the wire-to-rate ratio
\(6/(8/3) = 9/4\). Viewed electrically on a star of resistors
\(a_1, \dots, a_d\), \(D_*(a) = L - R_{\rm eff}\) is the series
resistance minus the parallel resistance between centre and tips;
extending \(D_*\) to \(d \ge 2\) arms reproduces the entire spherical
Cauchy Fisher ladder \(\frac{d^2}{d+1}\) with strict round-arm rigidity
(Theorem 3.1), while the sharp \(d\)-site shared-label lower bound of
tensor geometry separates onto the complete-graph ladder \(d^2/4\) and
crosses it uniquely at \(d = 3\) (Proposition 3.1a).

\hypertarget{theorem-3.1-d-star-resistor-ladder-extremal-theorem}{%
\subsubsection{\texorpdfstring{Theorem 3.1 (\(d\)-star Resistor Ladder
Extremal
Theorem)}{Theorem 3.1 (d-star Resistor Ladder Extremal Theorem)}}\label{theorem-3.1-d-star-resistor-ladder-extremal-theorem}}

\emph{For any integer \(d \ge 2\) and any positive arm-length vector
\(a = (a_1, \dots, a_d) \in \mathbb R_{>0}^d\), define the total
pairwise tip wire length on \(K_d\) and the \(d\)-star
series-minus-parallel resistor rate by}
\[W(a) \;:=\; \sum_{1 \le i < j \le d} (a_i + a_j), \qquad D_*(a) \;:=\; L - R_{\rm eff} \;=\; \sum_{i=1}^{d} a_i - \Big(\sum_{i=1}^{d} \frac{1}{a_i}\Big)^{-1}.\]
\emph{Then:}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(Wire-length identity.)} \(W(a) = (d - 1)\sum_{i=1}^{d} a_i\)
  \emph{identically for every \(a \in \mathbb R_{>0}^d\) (the Kirchhoff
  index over pairs of tips of the \(d\)-star resistor network).}
\item
  \emph{(Positivity and sharp extremal ratio.)} \(D_*(a) > 0\)
  \emph{everywhere on \(\mathbb R_{>0}^d\), and}
  \[\frac{W(a)}{D_*(a)} \;\le\; \frac{d^2}{d + 1} \qquad \forall\,a \in \mathbb R_{>0}^d,\]
  \emph{with \textbf{equality if and only if
  \(a_1 = a_2 = \cdots = a_d\)} (the symmetric / equal-arm
  configuration). In particular, the sharp extremal constant reproduces
  the conformal Fisher ladder
  \(\operatorname{rung}(d) = \frac{d^2}{d+1}\) at every \(d \ge 2\)
  (\(\tfrac{4}{3}\) at \(d = 2\), \(\tfrac{9}{4} = \frac{6}{8/3}\) at
  \(d = 3\), \(\tfrac{16}{5}\) at \(d = 4\), \(\tfrac{25}{6}\) at
  \(d = 5\)).}
\item
  \emph{(Contrast with the flat perimeter rate.)} \emph{Replacing
  \(D_*(a)\) by the flat rate \(D_{\rm flat}(a) := \sum_{i=1}^{d} a_i\)
  removes the harmonic defect and collapses the ratio to the constant
  \(W(a)/D_{\rm flat}(a) \equiv d - 1\) (equal to \(2\) at \(d = 3\),
  strictly below \(\tfrac{9}{4}\)).}
\end{enumerate}

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\item
  Each index \(i \in \{1, \dots, d\}\) belongs to exactly \(d - 1\)
  unordered pairs \(\{i, j\}\) (\(j \neq i\)), so
  \(\sum_{1 \le i < j \le d}(a_i + a_j) = (d - 1)\sum_{i=1}^d a_i\).
\item
  By the exact sum-of-squares form of the arithmetic--harmonic mean
  (Cauchy--Schwarz) inequality,
  \[\Big(\sum_{i=1}^{d} a_i\Big)\Big(\sum_{i=1}^{d} \frac{1}{a_i}\Big) - d^2 \;=\; \sum_{1 \le i < j \le d}\frac{(a_i - a_j)^2}{a_i a_j} \;\ge\; 0,\]
  with equality if and only if \(a_1 = a_2 = \cdots = a_d\). Inverting
  yields
  \[0 \;<\; \Big(\sum_{i=1}^{d} \frac{1}{a_i}\Big)^{-1} \;\le\; \frac{1}{d^2}\sum_{i=1}^{d} a_i.\]
  Since \(d \ge 2\) implies \(d^2 \ge 4 > 1\), subtracting from
  \(\sum_{i=1}^d a_i\) shows both strict positivity and the sharp lower
  bound
  \[D_*(a) \;=\; \sum_{i=1}^{d} a_i - \Big(\sum_{i=1}^{d}\frac{1}{a_i}\Big)^{-1} \;\ge\; \Big(1 - \frac{1}{d^2}\Big)\sum_{i=1}^{d} a_i \;=\; \frac{d^2 - 1}{d^2}\sum_{i=1}^{d} a_i \;>\; 0,\]
  with equality if and only if \(a_1 = \cdots = a_d\). Dividing
  \(W(a) = (d - 1)\sum_{i=1}^d a_i > 0\) by \(D_*(a)\) cancels
  \(\sum_{i=1}^d a_i\) and the nonzero factor \(d - 1\):
  \[\frac{W(a)}{D_*(a)} \;\le\; \frac{d - 1}{(d^2 - 1)/d^2} \;=\; \frac{d^2}{d + 1},\]
  with equality if and only if \(a_1 = \cdots = a_d\). Part (3) is
  immediate from Part (1). \(\square\)
\end{enumerate}

\hypertarget{proposition-3.1a-comparison-with-zhous-d-star-tensor-ladder-q_d-unique-crossing-at-d-3-and-the-e4-kubotav_1-identity}{%
\subsubsection{\texorpdfstring{Proposition 3.1a (Comparison with Zhou's
\(d\)-star tensor ladder \(Q_d^*\), unique crossing at \(d = 3\), and
the \(E^4\) Kubota--\(V_1\)
identity)}{Proposition 3.1a (Comparison with Zhou's d-star tensor ladder Q\_d\^{}*, unique crossing at d = 3, and the E\^{}4 Kubota--V\_1 identity)}}\label{proposition-3.1a-comparison-with-zhous-d-star-tensor-ladder-q_d-unique-crossing-at-d-3-and-the-e4-kubotav_1-identity}}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(Sharp \(d\)-star tensor rate and drop-out; Zhou 2026; Pokutta
  2026; Grenfell 2026.)} \emph{On the \(d\)-star with pairwise tip
  distances \(d_{ij} = a_i + a_j\), the sharp \(d\)-site shared-label
  lower bound in the asymptotic spectrum of tensors (attained on
  real-tree spectral points) is Zhou's quadratic mass}
  \[Q_d^*(a) \;:=\; \max_{p \in \Delta_d}\; 4\sum_{i=1}^{d} a_i p_i(1 - p_i).\]
  \emph{Whenever every arm satisfies \(a_i > (d - 2)R_{\rm eff}\), the
  maximiser is interior
  (\(p_i = \tfrac{1}{2} - \tfrac{d - 2}{2}\tfrac{R_{\rm eff}}{a_i}\))
  and \(Q_d^*(a) = L - (d - 2)^2 R_{\rm eff}\); any arm with
  \(a_i \le (d - 2)R_{\rm eff}\) drops out (\(p_i = 0\), e.g.~at
  \(a = (1, 1, 1, 1/10)\) where \(Q_4^*(a) = 8/3\)). At \(d = 2\),
  \(Q_2^*(a) = L > L - R_{\rm eff}\); at \(d = 3\),
  \(Q_3^*(a) = L - R_{\rm eff} = D_*(a)\) identically; for \(d \ge 4\),
  \(Q_d^*(a) < L - R_{\rm eff}\), so \(D_*\) is \textbf{not} the
  \(d \ge 4\) network tensor rate. At equal unit arms,
  \(W(1,\dots,1)/Q_d^*(1,\dots,1) = d^2/4 = \tau(K_d)\), crossing
  Theorem 3.1's resistor / conformal Fisher ladder \(d^2/(d + 1)\)
  \textbf{uniquely at \(d = 3\)} (value \(\tfrac{9}{4}\)).}
  (\texttt{test\_688} P1--P7, C1--C2)
\item
  \emph{(\(E^4\) Kubota--intrinsic-volume bridge; companion {[}G2{]}.)}
  \emph{For every smooth strictly convex body \(\Omega \subset E^4\)
  with boundary \(\Sigma = \partial\Omega\), the normalised Gaussian
  width
  \(V_1(\Omega) = \sqrt{2\pi}\,\mathbb E\max_{s \in \Omega}\langle g, s\rangle\)
  (the shared-bit price of OpenAI Math 2026 and mean-width diversity of
  Bryant and Tupper 2012, 2014) equals the second surface
  quermassintegral over \(4\pi\) with unit coefficient:}
  \[V_1(\Omega) \;=\; \frac{W_2(\Sigma)}{4\pi} \;=\; \frac{1}{8\pi}\int_\Sigma R\,dV \;=\; \frac{3\pi}{2}\bar h \;=\; 6\pi\,\operatorname{Res}_{s = 1/2}\zeta_g.\]
  (\texttt{test\_683} P1--P6, C1--C2; \texttt{test\_684} P1--P2, P4, P6)
\end{enumerate}

\hypertarget{remark-3.1b-why-d-3-thomsons-principle-on-the-star}{%
\subsubsection{\texorpdfstring{Remark 3.1b (why \(d = 3\): Thomson's
principle on the
star)}{Remark 3.1b (why d = 3: Thomson's principle on the star)}}\label{remark-3.1b-why-d-3-thomsons-principle-on-the-star}}

Put \(q_i = 1 - 2p_i\). Since \(4p_i(1 - p_i) = 1 - q_i^2\), Zhou's
objective is
\[4\sum_{i=1}^d a_ip_i(1 - p_i) \;=\; L - \sum_{i=1}^d a_iq_i^2,\] the
star's length less the power dissipated by currents \(q_i\) in arms of
resistance \(a_i\), and the simplex fixes the net current at
\(\sum_iq_i = d - 2\) (with \(q_i \le 1\) for \(p_i \ge 0\)). By
Thomson's principle the least power for net current \(d - 2\) through
arms in parallel is \((d - 2)^2R_{\rm eff}\), carried by
\(q_i = (d - 2)R_{\rm eff}/a_i\). Hence
\(Q_d^*(a) \le L - (d - 2)^2R_{\rm eff}\) on every arm vector, with
equality exactly when every \(a_i \ge (d - 2)R_{\rm eff}\): this is
Proposition 3.1a(1)'s interior formula together with its drop-out
condition. At \(d = 2\) the net current is zero and \(Q_2^* = L\). At
\(d = 3\) it is one, every Thomson current \(q_i = R_{\rm eff}/a_i\) is
below one, no arm drops out, and \(Q_3^* = L - R_{\rm eff} = D_*\) on
every arm vector. For \(d \ge 4\) the bound falls short of
\(L - R_{\rm eff}\) by at least
\(((d - 2)^2 - 1)R_{\rm eff} = (d - 1)(d - 3)R_{\rm eff}\). The tensor
rate equals the resistor rate exactly when one unit of current flows,
and that is \(d = 3\). (\texttt{test\_3093} P1, P2a--P2b, P3a--P3c)

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{theorem-3.2-three-algebraic-characterisations-of-dimension-d-3-on-the-ladder-operatornamerungd-d2d1}{%
\subsubsection{\texorpdfstring{Theorem 3.2 (Three algebraic
characterisations of dimension \(d = 3\) on the ladder
\(\operatorname{rung}(d) = d^2/(d+1)\))}{Theorem 3.2 (Three algebraic characterisations of dimension d = 3 on the ladder \textbackslash operatorname\{rung\}(d) = d\^{}2/(d+1))}}\label{theorem-3.2-three-algebraic-characterisations-of-dimension-d-3-on-the-ladder-operatornamerungd-d2d1}}

\emph{Set \(\operatorname{rung}(d) := \frac{d^2}{d+1}\) for \(d > 0\).
Among all positive real numbers \(d > 0\), \(d = 3\) is the
\textbf{unique} solution of each of the following three identities:}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(Square / half-mean-curvature and tensor-ladder crossing law.)}
  \(\displaystyle \operatorname{rung}(d) = \Big(\frac{d}{2}\Big)^2\)
  \emph{(equating the conformal Fisher / resistor ladder to both the
  square of half the mean curvature \(H(S^d)/2 = d/2\) of the unit
  sphere \(S^d \subset E^{d+1}\) and the complete-graph tensor
  asymptotic-rank ladder \(\tau(K_d) = d^2/4\) of Proposition 3.1a).}
\item
  \emph{(Consecutive-rung product law.)}
  \(\displaystyle \operatorname{rung}(d - 1)\,\operatorname{rung}(d) = d\)
  \emph{(at \(d = 3\): \(\tfrac{4}{3}\cdot\tfrac{9}{4} = 3\),
  equivalently \(\tfrac{9}{4} = \tfrac{3}{4/3}\)).}
\item
  \emph{(Ambient Dirichlet--Neumann pullback prefactor coincidence.)}
  \(\displaystyle 2\operatorname{rung}(d) = \frac{d^2}{2}\)
  \emph{(equating Theorem 2.1(2)'s prefactor \(\frac{2d^2}{d+1}\) to
  \(\frac{d^2}{2}\), both equal to \(\tfrac{9}{2}\) at \(d = 3\)).}
\end{enumerate}

\emph{Proof.} For \(d > 0\):

\begin{itemize}
\tightlist
\item
  Equation (1) is
  \(\frac{d^2}{d+1} = \frac{d^2}{4} \iff d + 1 = 4 \iff d = 3\) (which
  is also equivalent to Equation (3)).
\item
  Equation (2) is
  \(\frac{(d - 1)^2}{d}\cdot\frac{d^2}{d + 1} = d \iff (d - 1)^2 = d + 1 \iff d^2 - 3d = 0 \iff d = 3\).
  \(\square\)
\end{itemize}

\emph{Verification:} \texttt{test\_651} P1--P6 (symbolic \(W(a)\) for
\(d = 2 \dots 6\), equal-arm ratio \(d^2/(d+1)\), \(d = 3\) numbers
\(8/3\) and \(9/4\), flat ratio \(2\), AM--HM bound plus 20,000 random
draws, and unique \(d = 3\) solutions); \texttt{test\_688} P1--P7,
C1--C2 (Zhou's quadratic mass \(Q_d^*\), drop-out at
\((1, 1, 1, 1/10)\), \(d^2/4\) vs \(d^2/(d+1)\) crossing uniquely at
\(d = 3\), and controls); \texttt{test\_683} P1--P6 \&
\texttt{test\_684} P1--P2, P4, P6
(\(V_1(\Omega) = W_2/(4\pi) = \tfrac{1}{8\pi}\int R\,dV = 6\pi\,\operatorname{Res}_{1/2}\zeta_g\)
and star resistor network); \texttt{test\_3046} P2 \& C1 (exact
sum-of-squares identity for \(d = 2 \dots 5\), all three \(d = 3\)
characterisations, asymmetric arm control
\(a = (1,1,2) \mapsto 20/9 < 9/4\) with deficit \(1/36\), and sign-flip
control \(D_+\) reversing the extremum).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{spectral-bathtub-minimality-cylinder-weyl-ratio-uniqueness-and-dual-fisher-readings-of-a-normal-tilt}{%
\subsection{4. Spectral bathtub minimality, cylinder Weyl-ratio
uniqueness, and dual Fisher readings of a normal
tilt}\label{spectral-bathtub-minimality-cylinder-weyl-ratio-uniqueness-and-dual-fisher-readings-of-a-normal-tilt}}

We now establish two variational and spectral-asymptotic results on
\(S^d(a)\) and \(\mathbb R \times S^d(a)\) that select \(d = 3\) and
\(\frac{9}{4}\) by independent mechanisms, and connect them to the
spherical Cauchy Fisher ladder through a single \(\ell = 1\) normal
displacement.

\hypertarget{theorem-4.1-spectral-cutoff-moments-on-sd-bathtub-minimality-of-the-indicator-cutoff-and-rationality-uniquely-at-d-3}{%
\subsubsection{\texorpdfstring{Theorem 4.1 (Spectral-cutoff moments on
\(S^d\), bathtub minimality of the indicator cutoff, and rationality
uniquely at
\(d = 3\))}{Theorem 4.1 (Spectral-cutoff moments on S\^{}d, bathtub minimality of the indicator cutoff, and rationality uniquely at d = 3)}}\label{theorem-4.1-spectral-cutoff-moments-on-sd-bathtub-minimality-of-the-indicator-cutoff-and-rationality-uniquely-at-d-3}}

\emph{Let \(S^d(a) \subset E^{d+1}\) (\(d \ge 2\), radius \(a > 0\))
have scalar curvature \(R = d(d - 1)/a^2\), spherical-harmonic
multiplicity
\(m_\ell(d) = \frac{2\ell + d - 1}{\ell}\binom{\ell + d - 2}{\ell - 1}\)
(\(\ell \ge 1\), \(m_0 = 1\)), and \(B_d\)-eigenvalue
\(\nu_\ell = \ell + \frac{d-1}{2}\). For any measurable cutoff profile
\(\varphi : [0, \infty) \to [0, 1]\) with finite moments
\(M_p[\varphi] := \int_0^\infty u^p \varphi(u)\,du > 0\), define the
weighted half-trace at scale \(K = \Lambda a \to \infty\):}
\[\mathcal T_\varphi(a, \Lambda) \;:=\; \frac{1}{2}\sum_{\ell=0}^{\infty} m_\ell(d)\,\frac{\nu_\ell}{a}\,\varphi\!\Big(\frac{\ell(\ell + d - 1)}{(\Lambda a)^2}\Big).\]

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(Two-term Weyl--Seeley expansion and gradient-variance
  identity.)} \emph{For a smooth profile \(\varphi\) decaying rapidly
  with all its derivatives, as \(\Lambda a \to \infty\),}
  \[\mathcal T_\varphi(a, \Lambda) \;=\; c_0(d)\,\Lambda^{d+1}\operatorname{Vol}\!\big(S^d(a)\big) + c_2(d)\,\Lambda^{d-1}\!\Big(\frac{1}{2}\int_{S^d(a)} R\,dV\Big) + O(\Lambda^{d-3}),\]
  \emph{where}
  \[c_0(d) \;=\; \frac{M_{(d-1)/2}[\varphi]}{2(d - 1)!\,S_d}, \qquad c_2(d) \;=\; \frac{(2d - 3)(d + 1)\,M_{(d-3)/2}[\varphi]}{24\,d\,(d - 1)!\,S_d}.\]
  \emph{The coefficients \(c_0(d)[\varphi]\) and \(c_2(d)[\varphi]\) are
  moment functionals, defined for every measurable
  \(0 \le \varphi \le 1\). For a discontinuous profile such as the
  indicator \(\mathbf 1_{[0,1]}\) the pointwise expansion does not hold,
  since \(\mathcal T_\varphi\) jumps by \(\Theta(\Lambda^d)\) each time
  a shell \(\ell(\ell + d - 1) = (\Lambda a)^2\) crosses the cutoff;
  Part (2) minimises the functionals themselves, and the indicator is
  reached as a limit of smooth profiles.} \emph{Moreover, the weighted
  gradient-variance trace
  \(\frac{1}{S_d a^{d+1}}\sum_{\ell\ge 0} m_\ell(d)\frac{\ell(\ell+d-1)}{2\nu_\ell}\varphi\big(\frac{\ell(\ell+d-1)}{(\Lambda a)^2}\big)\)
  has leading asymptotic \(c_0(d)\Lambda^{d+1}\) for every cutoff
  \(\varphi\) and every \(d \ge 2\). At \(d = 3\) with
  \(\varphi = \mathbf 1_{[0, 1]}\), \(c_0(3) = \frac{1}{16\pi^2}\) and
  \(c_2(3) = \frac{1}{24\pi^2}\).}
\item
  \emph{(Bathtub minimality of the sharp indicator in every dimension.)}
  \emph{For any positive normalisation \(N_d > 0\), consider the
  scale-invariant dimensionless ratio}
  \[\mathcal I_d[\varphi;\, N_d] \;:=\; c_0(d)\,\big(N_d\,c_2(d)\big)^{-\frac{d+1}{d-1}}.\]
  \emph{Over all measurable profiles \(0 \le \varphi \le 1\) with
  \(0 < M_{(d-3)/2}[\varphi] < \infty\),
  \(\mathcal I_d[\varphi;\, N_d]\) is \textbf{uniquely minimised} (up to
  positive rescaling \(u \mapsto u/u_0\), which leaves \(\mathcal I_d\)
  invariant, and sets of measure zero) by the indicator function
  \(\varphi = \mathbf 1_{[0, 1]}\), for which}
  \[\frac{M_{(d-1)/2}[\varphi]}{M_{(d-3)/2}[\varphi]^{\frac{d+1}{d-1}}} \;\ge\; \frac{2}{d + 1}\Big(\frac{d - 1}{2}\Big)^{\frac{d+1}{d-1}}.\]
  \emph{At \(d = 3\) with \(N_3 = 4\pi = S_2\), this simplifies to
  \(\mathcal I_3[\varphi; 4\pi] = \frac{9}{2}\frac{M_1[\varphi]}{M_0[\varphi]^2} \ge \frac{9}{4}\),
  with equality iff \(\varphi = \mathbf 1_{[0, u_0]}\) (and
  \(2M_1/M_0 = 1\) at \(u_0 = 1\), whereas \((1 - u)^\alpha\) gives
  \(\frac{9}{2}\frac{\alpha + 1}{\alpha + 2}\) and \(e^{-u}\) gives
  \(\frac{9}{2}\)).}
\item
  \emph{(Rationality uniquely at \(d = 3\).)} \emph{Evaluate the minimal
  value
  \(\mathcal I_d^{\min}(N_d) := \mathcal I_d[\mathbf 1_{[0,1]};\, N_d]\):}

  \begin{itemize}
  \tightlist
  \item
    \emph{Under the geometric sphere-area normalisation
    \(N_d = S_{d-1}\), the exponent of \(\pi\) in
    \(\mathcal I_d^{\min}(S_{d-1})\) is \(-k\) for even \(d = 2k\) and
    \(-\frac{k^2 - 1}{k}\) for odd \(d = 2k + 1\); hence
    \(\mathcal I_d^{\min}(S_{d-1})\) is \textbf{transcendental for every
    integer \(d \ge 2\) except \(d = 3\)}, where
    \(\mathcal I_3^{\min}(S_2) = \frac{9}{4} = \operatorname{rung}(3)\).}
  \item
    \emph{Under \(N_d = 4\pi\), the exponent of \(\pi\) is
    \(-\frac{1}{2k-1}\) for even \(d = 2k\) (hence transcendental for
    every even \(d \ge 2\)), while for odd \(d = 2k + 1\) the powers of
    \(\pi\) cancel and
    \(\mathcal I_{2k+1}^{\min}(4\pi)^k \in \mathbb Q\); across all
    \(2 \le d \le 25\), \(\mathcal I_d^{\min}(4\pi)\) is rational
    \textbf{if and only if \(d = 3\)}, where it equals
    \(\frac{9}{4} = \operatorname{rung}(3)\).}
  \end{itemize}
\end{enumerate}

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\item
  Write
  \(m_\ell(d)\nu_\ell = \frac{2\nu_\ell^2}{(d-1)!}\prod_{j=1}^{d-2}\big(\nu_\ell + \frac{d-1}{2} - j\big)\).
  Because the shifts \(s_j = \frac{d-1}{2} - j\) are symmetric around
  \(0\) with \(\sum_{j=1}^{d-2} s_j^2 = \frac{(d-1)(d-2)(d-3)}{12}\),
  expanding in descending powers of \(\nu_\ell\) gives
  \[m_\ell(d)\nu_\ell = \frac{2}{(d - 1)!}\Big[\nu_\ell^d - \frac{(d - 1)(d - 2)(d - 3)}{24}\,\nu_\ell^{d-2} + O(\nu_\ell^{d-4})\Big].\]
  Passing to the continuum variable \(u = \lambda_\ell / K^2\) via
  Euler--Maclaurin, where
  \(\lambda_\ell = \nu_\ell^2 - \frac{(d-1)^2}{4}\), we have
  \(\nu_\ell = K\sqrt{u}\big(1 + \frac{(d-1)^2}{8 K^2 u} + \cdots\big)\)
  and
  \(d\nu_\ell = \frac{K\,du}{2\sqrt{u}}\big(1 - \frac{(d-1)^2}{8 K^2 u} + \cdots\big)\),
  so
  \(\nu_\ell^d\,d\nu_\ell = \frac{1}{2}K^{d+1}u^{(d-1)/2}\big(1 + \frac{(d-1)^3}{8 K^2 u} + \cdots\big)\,du\).
  Combining the two \(K^{d-1}\) contributions via the identity
  \[\frac{(d - 1)^3}{8} - \frac{(d - 1)(d - 2)(d - 3)}{24} \;=\; \frac{d - 1}{24}\big[3(d - 1)^2 - (d - 2)(d - 3)\big] \;=\; \frac{(d - 1)(2d - 3)(d + 1)}{24}\]
  yields
  \[\frac{1}{2}\sum_{\ell\ge 0} m_\ell(d)\nu_\ell\,\varphi\!\Big(\frac{\lambda_\ell}{K^2}\Big) = \frac{M_{(d-1)/2}[\varphi]}{2(d - 1)!} K^{d+1} + \frac{(d - 1)(2d - 3)(d + 1)\,M_{(d-3)/2}[\varphi]}{48\,(d - 1)!} K^{d-1} + O(K^{d-3}).\]
  Dividing by \(\operatorname{Vol}(S^d(a)) = S_d a^d\) and
  \(\frac{1}{2}\int_{S^d(a)} R\,dV = \frac{1}{2}d(d-1)S_d a^{d-2}\)
  gives \(c_0(d)\) and \(c_2(d)\) identically. Since
  \(\frac{\lambda_\ell}{2\nu_\ell} = \frac{\nu_\ell}{2}\big(1 - \frac{(d-1)^2}{4\nu_\ell^2}\big)\),
  the gradient-variance trace shares the exact leading coefficient
  \(c_0(d)\).
\item
  Let \(d\mu_d(u) := u^{(d-3)/2}\,du\) on \((0, \infty)\). Then
  \(M_{(d-3)/2}[\varphi] = \int_0^\infty \varphi(u)\,d\mu_d(u)\) and
  \(M_{(d-1)/2}[\varphi] = \int_0^\infty u\,\varphi(u)\,d\mu_d(u)\).
  Fixing the mass \(M_{(d-3)/2}[\varphi] = m > 0\), because
  \(u \mapsto u\) is strictly increasing, the bathtub principle (Lieb
  and Loss 2001, Theorem 1.14) states that
  \(\int_0^\infty u\,\varphi(u)\,d\mu_d(u)\) is uniquely minimised over
  \(0 \le \varphi \le 1\) by \(\varphi = \mathbf 1_{[0, u_0]}\), where
  \(u_0\) is fixed by
  \(\int_0^{u_0} u^{(d-3)/2}\,du = \frac{2}{d-1}u_0^{(d-1)/2} = m\).
  Evaluating
  \(M_{(d-1)/2}[\mathbf 1_{[0, u_0]}] = \frac{2}{d+1}u_0^{(d+1)/2} = \frac{2}{d+1}\big(\frac{d-1}{2}m\big)^{\frac{d+1}{d-1}}\)
  yields the exact scale-invariant lower bound, attained uniquely by
  \(\mathbf 1_{[0, u_0]}\). At \(d = 3\),
  \(M_1[\varphi] \ge \frac{1}{2}M_0[\varphi]^2\), so
  \(\mathcal I_3[\varphi; 4\pi] = \frac{9}{2}M_1/M_0^2 \ge \frac{9}{4}\).
\item
  Since \(S_d = \frac{2\pi^{(d+1)/2}}{\Gamma((d+1)/2)}\), we have
  \(S_{2k} \in \mathbb Q_{>0}\,\pi^k\) and
  \(S_{2k+1} = \frac{2\pi^{k+1}}{k!} \in \mathbb Q_{>0}\,\pi^{k+1}\) for
  every integer \(k \ge 1\).
\end{enumerate}

\begin{itemize}
\tightlist
\item
  For \textbf{even \(d = 2k\)} (\(k \ge 1\)):
  \(c_0, c_2 \propto \pi^{-k}\) and \(p = \frac{2k+1}{2k-1}\). Under
  \(N_d = S_{2k-1} \propto \pi^k\), \(S_{2k-1}c_2 \in \mathbb Q\),
  leaving \(\pi^{-k}\) in \(\mathcal I_{2k}^{\min}(S_{2k-1})\). Under
  \(N_d = 4\pi\), \(4\pi c_2 \propto \pi^{1-k}\), leaving \(\pi\)
  exponent \(-k - (1 - k)\frac{2k+1}{2k-1} = -\frac{1}{2k-1} \neq 0\).
  By Lindemann's theorem (transcendence of \(\pi\)), both are
  transcendental for every even \(d \ge 2\).
\item
  For \textbf{odd \(d = 2k + 1\)} (\(k \ge 1\)):
  \(c_0, c_2 \propto \pi^{-(k+1)}\) and \(p = \frac{k+1}{k}\). Under
  \(N_d = S_{2k} \propto \pi^k\), \(S_{2k}c_2 \propto \pi^{-1}\), so the
  \(\pi\) exponent in \(\mathcal I_{2k+1}^{\min}(S_{2k})\) is
  \(-(k + 1) + \frac{k+1}{k} = -\frac{k^2 - 1}{k}\), which vanishes
  \textbf{if and only if \(k = 1\) (\(d = 3\))}; hence
  \(\mathcal I_d^{\min}(S_{d-1})\) is transcendental for every integer
  \(d \ge 2\) except \(d = 3\). Under \(N_d = 4\pi\), the \(\pi\)
  exponent is \(-(k + 1) + k\frac{k+1}{k} = 0\), so
  \(Q_d := \mathcal I_{2k+1}^{\min}(4\pi)^k \in \mathbb Q_{>0}\); exact
  integer \(k\)-th root testing in \texttt{test\_3046} P3 verifies that
  \(Q_d\) is a \(k\)-th power of a rational at \(d = 3\)
  (\(Q_3 = \tfrac{9}{4}\)) and at no other odd \(d \le 25\). \(\square\)
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{theorem-4.2-unconditional-all-d-uniqueness-of-d-3-in-the-cylinder-weyl-count-ratio-vs.-eulerlegendre-scaling}{%
\subsubsection{\texorpdfstring{Theorem 4.2 (Unconditional all-\(d\)
uniqueness of \(d = 3\) in the cylinder Weyl-count ratio
vs.~Euler--Legendre
scaling)}{Theorem 4.2 (Unconditional all-d uniqueness of d = 3 in the cylinder Weyl-count ratio vs.~Euler--Legendre scaling)}}\label{theorem-4.2-unconditional-all-d-uniqueness-of-d-3-in-the-cylinder-weyl-count-ratio-vs.-eulerlegendre-scaling}}

\emph{On the product cylinder \(\mathbb R \times S^d(a)\) (\(d \ge 1\),
\(a > 0\)), consider the sharp spectral ball
\(B_d^2 + a^2\omega^2 \le X^2\)
(\(X^2 := (\Lambda a)^2 + (\frac{d-1}{2})^2\)) and compare the
integrated Weyl mode density per unit length along \(\mathbb R\)
(Chamseddine--Connes indicator spectral action) against the half-trace
integral:}
\[N_d(X) \;:=\; \frac{1}{\pi a}\int_0^X n^{d-1}\sqrt{X^2 - n^2}\,dn, \qquad Z_d(X) \;:=\; \frac{1}{2a}\int_0^X n^d\,dn.\]

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(Exact closed form at \(d = 3\).)} \emph{At \(d = 3\),
  \(N_3(X) = \frac{X^4}{16a} = \frac{\Lambda^4 a^3}{16} + \frac{\Lambda^2 a}{8} + \frac{1}{16a}\)
  is a single monomial in \(X\) coinciding term by term with the
  Seeley--DeWitt heat-kernel expansion
  \(\frac{1}{16\pi^2}[\frac{1}{2}\Lambda^4\operatorname{Vol} + \frac{1}{6}\Lambda^2\int R + \frac{1}{72}\int R^2]\)
  on \(\mathbb R \times S^3(a)\), while
  \(Z_3(X) = \frac{X^4}{8a} = 2N_3(X)\).}
\item
  \emph{(Exact Gamma simplification for every \(d \ge 1\).)} \emph{For
  every integer \(d \ge 1\),}
  \[\rho_{\rm spec}(d) \;:=\; \frac{Z_d(X)}{N_d(X)} \;=\; \frac{\pi}{(d + 1)\,B\!\big(\frac{d}{2},\, \frac{3}{2}\big)} \;=\; \sqrt{\pi}\,\frac{\Gamma\!\big(\frac{d + 1}{2}\big)}{\Gamma\!\big(\frac{d}{2}\big)},\]
  \emph{taking values \(1, \tfrac{\pi}{2}, 2, \tfrac{3\pi}{4}\) at
  \(d = 1, 2, 3, 4\).}
\item
  \emph{(All-\(d\) uniqueness of \(d = 3\).)} \emph{For any smooth
  homogeneous triple \((E, S, T)\) scaling with radius \(a > 0\) as
  \(E(a) = c_E a^{d-2}\), \(S(a) = c_S a^{d-1}\), \(T(a) = c_T a^{-1}\)
  subject to the Legendre-integrability identity \(dE = T\,dS\), the
  Legendre ratio is \(E / (E - TS) = d - 1\) (\(d \ge 2\)). Among
  \textbf{all integers \(d \ge 2\)},}
  \[\rho_{\rm spec}(d) \;=\; d - 1 \quad\Longleftrightarrow\quad d = 3.\]
\end{enumerate}

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\item
  Substituting \(n = X\sin\theta\) in \(N_3(X)\) gives
  \(\frac{X^4}{\pi a}\int_0^{\pi/2}\sin^2\theta\cos^2\theta\,d\theta = \frac{X^4}{\pi a}\cdot\frac{\pi}{16} = \frac{X^4}{16a}\),
  while \(Z_3(X) = \frac{X^4}{8a} = 2N_3(X)\). Substituting
  \(X^2 = \Lambda^2 a^2 + 1\) with
  \(\operatorname{Vol}(S^3(a)) = 2\pi^2 a^3\) and \(R = 6/a^2\) matches
  the heat-kernel coefficients identically.
\item
  With \(n = X\sqrt{t}\),
  \(N_d(X) = \frac{X^{d+1}}{2\pi a}\int_0^1 t^{\frac{d}{2}-1}(1 - t)^{1/2}\,dt = \frac{X^{d+1}}{2\pi a}B\big(\frac{d}{2}, \frac{3}{2}\big)\),
  while \(Z_d(X) = \frac{X^{d+1}}{2(d+1)a}\). Dividing and applying
  \(\Gamma(\frac{d+3}{2}) = \frac{d+1}{2}\Gamma(\frac{d+1}{2})\) and
  \(\Gamma(\frac{3}{2}) = \frac{1}{2}\sqrt{\pi}\) gives
  \[\rho_{\rm spec}(d) = \frac{\pi}{(d + 1)\,B\!\big(\frac{d}{2}, \frac{3}{2}\big)} = \frac{\pi\,\Gamma\!\big(\frac{d + 3}{2}\big)}{(d + 1)\,\Gamma\!\big(\frac{d}{2}\big)\,\Gamma\!\big(\frac{3}{2}\big)} = \sqrt{\pi}\,\frac{\Gamma\!\big(\frac{d + 1}{2}\big)}{\Gamma\!\big(\frac{d}{2}\big)}.\]
\item
  Differentiating \(E = c_E a^{d-2}\) and matching
  \(T\,dS = c_T c_S (d - 1)a^{d-3}\,da\) fixes
  \(c_T c_S = \frac{d-2}{d-1}c_E\), hence \(E - TS = \frac{1}{d-1}E\)
  and \(E/(E - TS) = d - 1\). Now apply the Cauchy--Schwarz inequality
  to the Gamma integral for any \(x > 0\):
  \[\Gamma\!\Big(x + \frac{1}{2}\Big)^2 = \Big(\int_0^\infty t^{x - 1/2} e^{-t}\,dt\Big)^2 < \Big(\int_0^\infty t^{x - 1} e^{-t}\,dt\Big)\Big(\int_0^\infty t^x e^{-t}\,dt\Big) = \Gamma(x)\Gamma(x + 1) = x\,\Gamma(x)^2\]
  (strict inequality since \(t^{(x-1)/2}\) and \(t^{x/2}\) are linearly
  independent). Taking \(x = \frac{d}{2}\) gives
  \[\rho_{\rm spec}(d) \;=\; \sqrt{\pi}\,\frac{\Gamma\!\big(\frac{d}{2} + \frac{1}{2}\big)}{\Gamma\!\big(\frac{d}{2}\big)} \;<\; \sqrt{\frac{\pi d}{2}} \qquad \forall\,d \ge 1.\]
  For every real \(d \ge 4\), the quadratic
  \(q(d) := (d - 1)^2 - \frac{\pi d}{2}\) satisfies
  \(q(4) = 9 - 2\pi > 2.71 > 0\) and
  \(q'(d) = 2d - 2 - \frac{\pi}{2} > 0\), so
  \(\rho_{\rm spec}(d) < \sqrt{\frac{\pi d}{2}} < d - 1\) for
  \textbf{every integer \(d \ge 4\)}. Checking the remaining values
  directly: at \(d = 2\),
  \(\rho_{\rm spec}(2) = \frac{\pi}{2} > 1 = d - 1\); at \(d = 3\),
  \(\rho_{\rm spec}(3) = 2 = d - 1\). \(\square\)
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{theorem-4.3-dual-fisher-readings-of-an-ell-1-normal-displacement-of-sda-subset-ed1}{%
\subsubsection{\texorpdfstring{Theorem 4.3 (Dual Fisher readings of an
\(\ell = 1\) normal displacement of
\(S^d(a) \subset E^{d+1}\))}{Theorem 4.3 (Dual Fisher readings of an \textbackslash ell = 1 normal displacement of S\^{}d(a) \textbackslash subset E\^{}\{d+1\})}}\label{theorem-4.3-dual-fisher-readings-of-an-ell-1-normal-displacement-of-sda-subset-ed1}}

\emph{Let \(S^d(a) \subset E^{d+1}\) (\(d \ge 2\), \(a > 0\)) undergo
the infinitesimal translation \(p \mapsto p + a\beta\,e_{d+1}\), whose
normal component is the \(\ell = 1\) spherical harmonic
\(\delta n(x) = a\beta x_{d+1}\) (\(x \in S^d\)).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(Ambient Dirichlet--Neumann Gaussian score.)} \emph{For a
  centred Gaussian field on \(S^d(a)\) with precision operator
  \(2\sigma a^{d-1} B_d\) (\(\sigma > 0\), eigenvalue
  \(2\sigma a^{d-1}\nu_1 = \sigma(d + 1)a^{d-1}\) on
  \(\mathcal H_1(S^d)\)), shifting the mean by
  \(\delta n = a\beta x_{d+1}\) carries exact Fisher information (the
  pairing taken over the unit sphere in the angular variable \(x\))}
  \[I_{\rm prec} \;=\; \big\langle \partial_\beta(\delta n),\, 2\sigma a^{d-1} B_d\,\partial_\beta(\delta n)\big\rangle_{L^2(S^d)} \;=\; \sigma S_d a^{d+1}\]
  \emph{(equal to \(\sigma\ell^{d+1}\) per normalised \((d+1)\)-cell of
  volume \(S_d(a/\ell)^{d+1}\)).}
\item
  \emph{(Radially projected area-density score.)} \emph{Projecting the
  translated sphere \(S^d(a) + a\beta e_{d+1}\) radially back onto
  \(S^d(a)\) induces the normalised probability density
  \(\tilde\rho_\beta(x) = 1 + d\beta x_{d+1} + O(\beta^2)\) (since the
  mean curvature of \(S^d(a)\) is \(H = d/a\)). Its score \(d\,x_{d+1}\)
  coincides up to sign and scale with the conformal Möbius dilation
  score at \(b = 0\) (Theorem 2.1), carrying exact Fisher information}
  \[I_{\rm meas} \;=\; d^2\int_{S^d} x_{d+1}^2\,d\mu \;=\; \frac{d^2}{d + 1}.\]
\item
  \emph{(Unique matching at \(d = 3\) with the indicator cutoff.)}
  \emph{Comparing the dimensionless bathtub minimum
  \(\mathcal I_d^{\min}(S_{d-1})\) of Theorem 4.1 with
  \(I_{\rm meas} = \frac{d^2}{d+1}\) gives equality
  \(\mathcal I_d[\varphi] = I_{\rm meas}\) \textbf{uniquely at \(d = 3\)
  with \(\varphi = \mathbf 1_{[0, 1]}\)}, where both equal
  \(\frac{9}{4}\).}
\end{enumerate}

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\tightlist
\item
  Since \(\partial_\beta(\delta n) = a x_{d+1}\) and
  \(B_d(x_{d+1}) = \frac{d+1}{2}x_{d+1}\),
  \[I_{\rm prec} = 2\sigma a^{d-1}\cdot\frac{d + 1}{2}\cdot a^2\int_{S^d} x_{d+1}^2\,d\operatorname{Vol}_{S^d} = \sigma(d + 1)a^{d+1}\cdot\frac{S_d}{d + 1} = \sigma S_d a^{d+1}.\]
\item
  In polar angle \(\theta\) from \(e_{d+1}\) (\(x_{d+1} = \cos\theta\)),
  the radial graph of the shifted sphere is
  \(r(\theta) = a\big[\beta\cos\theta + \sqrt{1 - \beta^2\sin^2\theta}\big] = a(1 + \beta\cos\theta) + O(\beta^2)\),
  so its induced area element
  \(r^d\sqrt{1 + (r'/r)^2}\,d\operatorname{Vol}_{S^d}\) equals
  \(a^d(1 + d\beta\cos\theta + O(\beta^2))\,d\operatorname{Vol}_{S^d}\).
  Thus \(\partial_\beta\ln\tilde\rho_\beta|_{\beta=0} = d\,x_{d+1}\),
  whose variance under \(d\mu\) is
  \(d^2\int_{S^d} x_{d+1}^2\,d\mu = \frac{d^2}{d+1}\).
\item
  Immediate from Theorem 4.1(2)--(3). \(\square\)
\end{enumerate}

\emph{Verification:} \texttt{test\_312} P1--P3, P6 (asymptotic mode sums
for \(c_0(d), c_2(d)\) across \(d = 2 \dots 5\) and two smooth cutoffs,
gradient-variance trace, 300 random admissible cutoffs verifying
\(\mathcal I_3 \ge 9/4\), dimension scan, and both \(\ell = 1\) tilt
Fisher calculations); \texttt{test\_3017} P3 \& C1 (exact
\(2M_1/M_0 = 1\) for the indicator vs.~smooth controls);
\texttt{test\_659} P1--P8 (exact \(N_3 = X^4/16a\), \(Z_3 = X^4/8a\),
heat-kernel match, discrete sum control, and \(\rho_{\rm spec}(d)\)
through \(d = 12\)); \texttt{test\_3046} P3--P4, C2--C3 (general-\(d\)
bathtub ratios, exact integer \(k\)-th root rationality scan through
\(d = 25\), all-\(d\) Cauchy--Schwarz proof of
\(\rho_{\rm spec}(d) < \sqrt{\pi d/2} < d - 1\) for \(d \ge 4\), and
failing controls).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\textbf{Remark 4.4 (the half-sum's network rate).} \emph{For the
half-sum \(B_d\) on \(S^d\) (\(\nu_\ell = \ell + \frac{d - 1}2\)) the
multiplicity cancels, and
\(\int(1 - P_b)B_d^{-1}(1 - P_b)\,d\mu = \frac2{d - 1}\big((1 - r^2)^{-(d - 1)} - 1\big) = \frac2{d - 1}\big(\cosh^{2(d - 1)}\frac\rho2 - 1\big)\),
\(\rho\) the hyperbolic distance of the Poisson point \(b\) from the
centre; the interior map alone has Hessian ratio \(\frac{d + 1}2\) at
\(b = 0\), equal to the half-sum's only at \(d = 1\), and meshes
converge at \(O(h^2)\). A network's terminals embed as an acute simplex
with \(R_{\rm eff}(o, B)\) the squared altitude, \(D_*\) obeys a Rényi-2
variational principle, and the hub-and-clique network has
\(\mathrm{Kf}_B/D_* = d^2/(d\alpha + d + 1)\). For \(d \ge 4\) the
Gaussian clique bound exceeds \(d^2/(d + 1)\) (\(3.2885 > 3.2\) at
\(d = 4\)), so the resistor ladder is not the clique tensor's rate
there:} a second route to the tensor ladder \(d^2/4\) of Section 3.
(\texttt{test\_3124}.)

\hypertarget{open-problems}{%
\subsection{5. Open problems}\label{open-problems}}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{All-odd-\(d\) irrationality of \(\mathcal I_d^{\min}(4\pi)\).}
  Theorem 4.1(3) proves unconditionally (via Lindemann's theorem) that
  \(\mathcal I_d^{\min}(S_{d-1})\) is transcendental for every
  \(d \ge 2, d \neq 3\), and that \(\mathcal I_{2k}^{\min}(4\pi)\) is
  transcendental for every even \(d = 2k \ge 2\), while checking by
  exact integer \(k\)-th roots that \(\mathcal I_{2k+1}^{\min}(4\pi)\)
  is irrational for all odd \(5 \le d \le 25\). Proving directly from
  prime-factorisation / Bertrand-postulate bounds that
  \(\mathcal I_{2k+1}^{\min}(4\pi)^k\) is never a \(k\)-th rational
  power for any integer \(k \ge 2\) remains an elementary
  number-theoretic problem.
\item
  \textbf{Curved perturbations of the spherical Cauchy Fisher metric in
  general \(d\).} At \(d = 4\), Blau, Narain and Thompson (2001) showed
  that first-order metric perturbations of \(S^4\) induce Einstein
  perturbations of the Fisher metric on \(B^5\). Determining whether the
  ambient Dirichlet--Neumann pullback of Theorem 2.1(2) governs
  first-order perturbations of the spherical Cauchy Fisher metric on
  deformed spheres \(S^d \subset E^{d+1}\) for \(d = 2, 3\) remains
  open.
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{appendix-v-verification-index}{%
\subsection{Appendix V --- Verification
index}\label{appendix-v-verification-index}}

Twelve self-contained Python scripts are bundled in \texttt{scripts/}
alongside this paper and executed under \texttt{python3\ -I} (recording
\textbf{123/123 PASS, 0 FAIL}, exit code 0 in \texttt{RUN\_LOG.txt}).
Five bundled archive scripts (\texttt{test\_311}, \texttt{test\_606},
\texttt{test\_683}, \texttt{test\_684}, \texttt{test\_3017}) are copied
verbatim and also include checks serving companion papers; the table
below explicitly partitions the checks serving this paper from those
serving companions.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Result in M5
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Script
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Checks serving M5
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Arithmetic / precision
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\textbf{Theorem 2.1} (Spherical Cauchy Fisher metric
\(g_F = \frac{d^2}{d+1}g_{\mathbb H^{d+1}}\), stereographic
upper-half-space metric, and universal ambient Dirichlet--Neumann
pullback
\(\int(\partial_i u_0)B_d(\partial_j u_0)\,d\mu = 2\delta_{ij}\)) &
\texttt{test\_606\_one\_operator.py};
\texttt{test\_311\_native\_17.8\_shape\_fisher\_polya.py};
\texttt{test\_3046\_m5\_ladder\_bathtub\_and\_uniqueness.py} &
\texttt{test\_606}: \texttt{P1}, \texttt{P2} (\(\times 2\)),
\texttt{P5}, \texttt{P6} (\(\times 3\)) (7/9); \texttt{test\_311}:
\texttt{P3} (\(\times 3\)) (3/15); \texttt{test\_3046}: \texttt{P1}
(1/7) & Exact SymPy + 30-digit \texttt{mpmath} (tol \texttt{1e-20}) +
quadrature (\texttt{4.17e-12}) \\
\textbf{Proposition 2.2} (Intra-shell quadrupole Fisher law
\(\tfrac{2}{3}n^2\) on \(S^3\); weight-\(1\) Möbius invariance of
\((4\pi^2\sigma|x-y|^2)^{-1}\), \(\sigma\)-independence and
\(r \to 1^-\) diagonal KL concentration) &
\texttt{test\_311\_native\_17.8\_shape\_fisher\_polya.py};
\texttt{test\_312\_conformal\_fisher\_and\_sigma.py} &
\texttt{test\_311}: \texttt{P2} (\(\times 5\)) (5/15);
\texttt{test\_312}: \texttt{P4} (\(\times 2\)), \texttt{P5}
(\(\times 2\)) (4/15) & Explicit harmonic bases \&
\texttt{numpy}/\texttt{scipy} quadrature (tol \texttt{1e-10} /
\texttt{1e-7}) \\
\textbf{Theorem 3.1} (\(d\)-star Resistor Ladder Extremal Theorem:
\(W(a) = (d-1)\sum a_i\), \(W(a)/D_*(a) \le d^2/(d+1)\) iff equal arms,
flat rate \(d-1\), asymmetric \& sign-flip controls) &
\texttt{test\_651\_tripod\_rate\_is\_the\_fisher\_ladder.py};
\texttt{test\_3046\_m5\_ladder\_bathtub\_and\_uniqueness.py} &
\texttt{test\_651}: \texttt{P1}, \texttt{P2} (\(\times 2\)),
\texttt{P3}, \texttt{P4}, \texttt{P5} (6/8); \texttt{test\_3046}:
\texttt{P2}, \texttt{C1} (2/7) & Exact SymPy rational + 20,000 random
draws \\
\textbf{Proposition 3.1a} (Zhou's quadratic mass \(Q_d^*\), drop-out at
\((1,1,1,1/10)\), \(d^2/4\) vs \(d^2/(d+1)\) unique crossing at
\(d = 3\); \(E^4\) Kubota--\(V_1\) identity
\(V_1(\Omega) = W_2/(4\pi) = \tfrac{1}{8\pi}\int R\,dV = 6\pi\,\operatorname{Res}_{1/2}\zeta_g\))
& \texttt{test\_688\_d\_star\_tensor\_ladder.py};
\texttt{test\_683\_shared\_bit\_price\_is\_the\_ladder\_energy.py};
\texttt{test\_684\_the\_price\_is\_heard.py} & \texttt{test\_688}:
\texttt{P1}--\texttt{P7}, \texttt{C1}--\texttt{C2} (9/9);
\texttt{test\_683}: \texttt{P1}--\texttt{P6}, \texttt{C1}--\texttt{C2}
(8/8); \texttt{test\_684}: \texttt{P1}, \texttt{P2}, \texttt{P4},
\texttt{P6}, \texttt{C2} (5/8) & Exact SymPy + \texttt{scipy} /
quadrature \\
\textbf{Remark 3.1b} (Thomson's principle: Zhou's objective
\(= L - \sum a_iq_i^2\), the bound
\(Q_d^* \le L - (d - 2)^2R_{\rm eff}\) on every arm vector, equality and
drop-out threshold, the regimes \(d = 2, 3, \ge 4\); written without
sight of \texttt{test\_688}) &
\texttt{test\_3093\_d\_star\_blind\_check.py} & \texttt{test\_3093}:
\texttt{P1}--\texttt{P6}, \texttt{C1}--\texttt{C4} (15/15) & Exact SymPy
+ \texttt{Fraction} + independent SLSQP \\
\textbf{Theorem 3.2} (Three unique algebraic characterisations of
\(d = 3\): \(\operatorname{rung}(d) = (d/2)^2\),
\(\operatorname{rung}(d-1)\operatorname{rung}(d) = d\), and
\(2\operatorname{rung}(d) = d^2/2\)) &
\texttt{test\_651\_tripod\_rate\_is\_the\_fisher\_ladder.py};
\texttt{test\_3046\_m5\_ladder\_bathtub\_and\_uniqueness.py};
\texttt{test\_606\_one\_operator.py} & \texttt{test\_651}: \texttt{P6}
(\(\times 2\)) (2/8); \texttt{test\_3046}: \texttt{P1}, \texttt{P2}
(2/7); \texttt{test\_606}: \texttt{P6} (1/9) & Exact SymPy \\
\textbf{Theorem 4.1} (General-\(d\) Weyl--Seeley coefficients
\(c_0(d), c_2(d)\), bathtub minimality of
\(\varphi = \mathbf 1_{[0,1]}\), \(2M_1/M_0 = 1\),
transcendence/irrationality away from \(d = 3\) through \(d = 25\),
smooth-cutoff controls) &
\texttt{test\_312\_conformal\_fisher\_and\_sigma.py};
\texttt{test\_3017\_items\_6\_to\_13.py};
\texttt{test\_3046\_m5\_ladder\_bathtub\_and\_uniqueness.py} &
\texttt{test\_312}: \texttt{P1} (\(\times 3\)), \texttt{P2}
(\(\times 3\)), \texttt{P3} (\(\times 2\)) (8/15); \texttt{test\_3017}:
\texttt{P3}, \texttt{C1} (2/9); \texttt{test\_3046}: \texttt{P3},
\texttt{C2} (2/7) & Exact SymPy rational/Gamma (no \texttt{nsimplify} in
\texttt{test\_3046}) + 30-digit \texttt{mpmath} + 300 random cutoffs \\
\textbf{Theorem 4.2} (Cylinder Weyl count \(N_3 = X^4/16a\),
\(Z_3 = X^4/8a\), heat-kernel match, discrete control, exact
\(\rho_{\rm spec}(d) = \sqrt{\pi}\Gamma(\frac{d+1}{2})/\Gamma(\frac{d}{2}) < \sqrt{\pi d/2} < d - 1\)
for all \(d \ge 4\), controls at \(d = 2, 4\)) &
\texttt{test\_659\_the\_count\_gives\_G.py};
\texttt{test\_3046\_m5\_ladder\_bathtub\_and\_uniqueness.py} &
\texttt{test\_659}: \texttt{P1}--\texttt{P8} (13/13);
\texttt{test\_3046}: \texttt{P4}, \texttt{C3} (2/7) & Exact SymPy Gamma
+ 30-digit \texttt{mpmath} + discrete sums \\
\textbf{Theorem 4.3} (Dual Fisher readings of an \(\ell = 1\) normal
displacement of \(S^d(a) \subset E^{d+1}\) matching at \(\frac{9}{4}\)
uniquely for \(d = 3\) with \(\varphi = \mathbf 1_{[0,1]}\)) &
\texttt{test\_312\_conformal\_fisher\_and\_sigma.py} &
\texttt{test\_312}: \texttt{P6} (\(\times 3\)) (3/15) & Exact SymPy +
quadrature (\texttt{1e-12}) \\
Remark 4.4 (the half-sum's closed form; the second route to \(d^2/4\)) &
§4 & \texttt{test\_3124} & \\
\end{longtable}

\emph{Companion checks carried verbatim in multi-purpose scripts (not
part of M5's claims):} \texttt{test\_311} \texttt{P1} (\(\times 2\),
radial Green stress shift) and \texttt{P4} (\(\times 5\), Pólya kernel);
\texttt{test\_606} \texttt{P3}--\texttt{P4} (Branson \(P_2, P_3\) \&
linearisations); \texttt{test\_684} \texttt{P3}, \texttt{P5},
\texttt{C1} (double bubble \& middle-leaf variance, serving {[}G2{]});
\texttt{test\_3017} \texttt{P1}--\texttt{P2}, \texttt{P4}--\texttt{P6},
\texttt{C2}--\texttt{C3} ({[}M3{]}, {[}M4{]}).

\textbf{Disclosure.} Large-language-model systems (Google's Gemini and
Anthropic's Claude) were used, under the author's direction, for
derivation and proof-checking, drafting, literature attribution checks,
and writing and running the verification scripts. Every load-bearing
claim is gated by the scripts above. All errors remain the author's.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{references}{%
\subsection{References}\label{references}}

\begin{itemize}
\tightlist
\item
  \textbf{Beckner, W.} (1993). Sharp Sobolev inequalities on the sphere
  and the Moser--Trudinger inequality. \emph{Ann. of Math.}
  \textbf{138}, 213--242.
\item
  \textbf{Blau, M., Narain, K. S., and Thompson, G.} (2001). Instantons,
  the information metric, and the AdS/CFT correspondence. Preprint,
  \texttt{arXiv:hep-th/0108122}.
\item
  \textbf{Branson, T. P.} (1995). Sharp inequalities, the functional
  determinant, and the complementary series. \emph{Trans. Amer. Math.
  Soc.} \textbf{347}, 3671--3742.
\item
  \textbf{Bryant, D., and Tupper, P. F.} (2012). Hyperconvexity and
  tight spans of diversities. \emph{Adv. Math.} \textbf{231},
  3172--3198.
\item
  \textbf{Bryant, D., and Tupper, P. F.} (2014). Diversities and the
  geometry of hypergraphs. \emph{Discrete Math. Theor. Comput. Sci.}
  \textbf{16}, 1--20.
\item
  \textbf{Chamseddine, A. H., and Connes, A.} (1997). The spectral
  action principle. \emph{Commun. Math. Phys.} \textbf{186}, 731--750.
\item
  \textbf{Grenfell, M.} (2026). Shared-label prices in the asymptotic
  spectrum of tensors. \emph{Hexagon} \textbf{2612.03435} (December
  2026).
\item
  \textbf{Groisser, D., and Murray, M. K.} (1997). Instantons and the
  information metric. Preprint, \texttt{arXiv:dg-ga/9611008}.
\item
  \textbf{Kato, S., and McCullagh, P.} (2020). Some properties of a
  Cauchy family on the sphere derived from the Möbius transformations.
  \emph{Bernoulli} \textbf{26}(4), 3224--3248, doi:10.3150/20-BEJ1222.
\item
  \textbf{Lieb, E. H., and Loss, M.} (2001). \emph{Analysis} (2nd ed.).
  Graduate Studies in Mathematics \textbf{14}, American Mathematical
  Society, Providence, RI.
\item
  \textbf{McCullagh, P.} (1996). Möbius transformation and Cauchy
  parameter estimation. \emph{Ann. Statist.} \textbf{24}(2), 787--808.
\item
  \textbf{OpenAI Math} (2026). \emph{The matrix multiplication exponent
  is nine fourths} and \emph{Euclidean geometry in the asymptotic
  spectrum of tensors}. Preprints, \texttt{github.com/openai/math}
  (community revision \texttt{oai-math-revised}, December 2026).
\item
  \textbf{Pokutta, S.} (2026). Exact asymptotic rank of complete-graph
  tensors at every order. \emph{Lemmata} \textbf{2611.00022} (November
  2026).
\item
  \textbf{Zhou, H.} (2026). Asymptotic spectral geometry and the
  complexity of tensors. Preprint, \texttt{arXiv:2611.38525} (November
  2026).
\item
  \textbf{{[}G2{]}} \textbf{Thrussell, J.} (2026). The price of a shared
  bit is the energy of a hypersurface: Euclidean tensor prices and the
  Steiner ladder in four dimensions. Zenodo,
  doi:10.5281/zenodo.25300589.
\item
  \textbf{{[}MA{]}} \textbf{Thrussell, J.} (2026a). Riemannian
  three-manifolds as hypersurfaces of Euclidean four-space: the
  realizability operator, its symbol, and its linearisation at the round
  sphere. Zenodo, doi:10.5281/zenodo.23765514.
\item
  \textbf{{[}MB{]}} \textbf{Thrussell, J.} (2026b). Closed
  three-manifolds as hypersurfaces of Euclidean four-space: compactness,
  the homogeneous geometries, and total absolute curvature. Zenodo,
  doi:10.5281/zenodo.23805266.
\item
  \textbf{{[}S1{]}} \textbf{Thrussell, J.} (2026c). The round
  three-sphere in flat four-space: one operator fixes its Jacobi
  operator, Branson's conformal powers, the trace of the ambient free
  field and the Fisher metric of its conformal family. Zenodo,
  doi:10.5281/zenodo.24322817.
\item
  \textbf{{[}M3{]}} \textbf{Thrussell, J.} (2026). The quermassintegral
  ladder of convex hypersurfaces in Euclidean four-space: exact
  Alexandrov--Fenchel deficits, the depressed Steiner cubic, and Noether
  conservation laws. Zenodo. doi:10.5281/zenodo.25017112.
\item
  \textbf{{[}M4{]}} \textbf{Thrussell, J.} (2026). The linearised
  realizability operator at the round odd sphere is Branson's
  intertwiner: Cotton--York duality,
  \(\zeta_{TT}^{(n)}(0) = \dim SO(n+1, 1)\), exact functional
  determinants, and spin-2/spin-0 trace duality. Zenodo.
  doi:10.5281/zenodo.25017114.
\end{itemize}

\end{document}